\documentclass[aps,prd,reprint,amsmath,amssymb,superscriptaddress,longbibliography,floatfix]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,graphicx,bm}
\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}
\usepackage{orcidlink}

\newcommand{\z}{\zeta}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\lp}{\ell_{\rm P}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\graphicspath{{figures/}}

\begin{document}

\title{The music of primes in black-hole curvature}

\author{Kimet Jusufi\,\orcidlink{0000-0003-0527-4177}}
\email{kimet.jusufi@unite.edu.mk}
\affiliation{Physics Department, University of Tetova, 1200 Tetova, North Macedonia}

\date{December 1, 2026}

\begin{abstract}
Can the spectrum of the Riemann zeta function be written into the curvature of an arithmetic black-hole model and read back as prime numbers? We address this question within an effective entropy--geometry correspondence in which the energy of a squarefree arithmetic gas is identified with $A/(4\lp^{2})$. The leading microcanonical entropy reproduces the Schwarzschild geometry, while the residues at the poles $s=\rho/2$ inherited from the nontrivial zeros generate oscillatory, nonperturbative corrections, validated against the exact squarefree count. These oscillations exist only in the microcanonical ensemble, since canonical energy fluctuations of the order of the energy itself average them out. The Ricci and first-order Kretschmann responses carry the same frequencies with different complex weights. Their intensity spectra resolve differences $\gamma_m-\gamma_n$ of zero ordinates, and long-lag correlation spectra recover the ordinates themselves. Mode-by-mode inversion of either invariant yields the same signal, which, together with the smooth terms of the explicit formula, converges to a weighted prime-power comb at $A=8Gk\ln p$, conditional on the Riemann hypothesis. With no prime positions as input, increasing the number of zeros $N$ produces peaks at the prime powers, resolving labels $e^{A/(8G)}\lesssim\gamma_N$ and hence any prime with enough zeros, with weights $\ln p/p^{k/2}$, and reproduces the Chebyshev staircase. The result is a spectral reconstruction within the model rather than a gravitational derivation of the primes, and the inversion is severely ill-conditioned.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}
Black holes carry the Bekenstein--Hawking entropy $S_{\rm BH}=A/(4G)$~\cite{Bekenstein1973,Hawking1975}, yet the microscopic origin of this entropy remains unresolved. Quantum corrections beyond the area law are expected on general grounds; the best established is a logarithmic term whose coefficient depends on the underlying theory~\cite{KaulMajumdar,Carlip,Sen}. Thermodynamic approaches to gravity suggest that such corrections should also feed back into the geometry~\cite{Jacobson,Padmanabhan}. The entropy--geometry correspondence makes this feedback concrete: it uses the horizon first law to associate a static metric, within a chosen ansatz, with a prescribed entropy function $S(r)$. It has been used to construct effective matter sectors of entropic origin~\cite{AnandMatter} and to study topological and optical signatures of modified black-hole entropies~\cite{AnandTopo}.

The arithmetic gas, also called the primon or Riemann gas, provides a statistical-mechanical setting in which the distribution of prime numbers becomes a thermodynamic question~\cite{Julia,Spector,BakasBowick}. Each prime $p$ labels a bosonic mode of dimensionless energy $\epsilon_p=\ln p$ with occupation number $a_p\in\{0,1,2,\ldots\}$. By unique factorization, every configuration of finite total energy is labeled by the integer $n=\prod_p p^{a_p}$ and has energy $E_n=\sum_p a_p\epsilon_p=\ln n$. The canonical partition function is therefore the Euler product,
\begin{equation}
 Z_{\rm ar}(\beta)=\sum_{n\ge1}e^{-\beta\ln n}=\prod_p\bigl(1-p^{-\beta}\bigr)^{-1}=\z(\beta),
 \label{eq:euler}
\end{equation}
with inverse temperature $\beta>1$. Restricting each mode to $a_p\in\{0,1\}$ gives the squarefree gas with partition function $\z(\beta)/\z(2\beta)$; it is fermionic in the sense of occupation statistics only, and no spin degree of freedom is implied. A closely related quantum statistical system, whose partition function is also $\z(\beta)$ and which undergoes a phase transition with spontaneous symmetry breaking at $\beta=1$, was constructed by Bost and Connes~\cite{BostConnes}.

Riemann's 1859 memoir~\cite{Riemann1859} showed that the distribution of the primes is governed by the nontrivial zeros of $\z(s)$, a connection made exact by the explicit formula of von Mangoldt~\cite{vonMangoldt}. The statistics of these zeros give the present setting a broader resonance. Local statistics of the unfolded zeros are conjectured to approach those of the Gaussian unitary ensemble (GUE) at large height, supported by partial analytical results and extensive numerics~\cite{Montgomery,Odlyzko,BGS,Mehta}. According to a conjecture attributed to Hilbert and P\'olya, the ordinates of the zeros are the eigenvalues of a self-adjoint operator. This idea has motivated interpretations of the zeros as the spectrum of a hypothetical chaotic Hamiltonian~\cite{BerryKeating,BerryKeatingSIAM,Bogomolny}, a trace formula on the noncommutative space of ad\`ele classes~\cite{Connes}, and explicit quantum-mechanical models, including a one-dimensional fractal potential~\cite{WuSprung} and Landau levels of a charged particle~\cite{SierraTownsend}. In a black-hole setting, Giri~\cite{Giri} proposed a realization in which the near-horizon normal modes of a massive scalar field in the Schwarzschild geometry, with a boundary condition motivated by Bekenstein's area quantization~\cite{Bekenstein1974}, coincide with the nontrivial zeros. Hartnoll and Yang~\cite{HartnollYang} obtained a dual gas of prime-labeled oscillators from automorphic $L$-functions in their semiclassical treatment of gravitational dynamics near a spacelike singularity. Random-matrix models capture the moments of $\z$ on the critical line~\cite{KeatingSnaith}, and spectral ramps appear both in black-hole spectral form factors~\cite{Cotler} and in an analytic zeta-function construction~\cite{ZetaRamp}.\\

Following Ref.~\cite{JusufiAnand}, we use the arithmetic entropy as the input of an effective geometric model. The microscopic degrees of freedom of the black hole remain unknown, and the link to gravity rests on two explicit modeling assumptions: (i) the dimensionless gas energy is identified with $A/(4G)$ in units $\hbar=c=k_{\rm B}=1$; and (ii) the entropy--geometry correspondence is used to reconstruct a static metric from the resulting entropy. Reference~\cite{JusufiAnand} expanded the canonical ensemble about the pole at $\beta=1$, which yields a logarithmic correction. Here we instead invert the Laplace transform of the squarefree partition function to obtain a smoothed microcanonical state count. Its leading term gives a Schwarzschild background, and its residues at the poles generated by the nontrivial zeros give oscillatory corrections. In contrast to spectral realizations of the Hilbert--P\'olya type~\cite{BerryKeating,Connes,SierraTownsend,Giri}, we do not postulate an operator whose eigenvalues are the zeros: the ordinates enter the geometry through the thermodynamics of the arithmetic gas, and the question is how faithfully the curvature carries them.

This raises a sharp question: do the arithmetic oscillations survive in coordinate-invariant measures of curvature, and which features of the zero spectrum can be read off from them? Because metric components are coordinate dependent, we work with the Ricci scalar $R$ and the Kretschmann scalar $\mathcal K$. Our main results are as follows. (1) On the Ricci-flat background the zero residues source a Ricci response that is exactly linear in the lapse perturbation and is governed, at large area, by the third entropy derivative; the first-order Kretschmann response is proportional to it at leading order but requires a much smaller perturbation amplitude to be valid. (2) Exact finite-mode identities show that windowed intensity spectra of either response peak at differences $\gamma_m-\gamma_n$ of zero ordinates (Fig.~\ref{fig:gaps}), while long-lag correlation spectra peak at the ordinates themselves (Fig.~\ref{fig:lag}); the exact identities, Poisson-spacing controls, and a scan of the smoothing width show what these spectra do and do not test. (3) Normalizing the complex curvature modes by their known transfer weights gives the same signal for both invariants; combined with the smooth terms of the explicit formula, it converges distributionally to the weighted prime-power comb, whose peaks, integrated weights, and cumulative staircase we reconstruct numerically (Figs.~\ref{fig:primeReconstruction}--\ref{fig:stairs}). (4) In an exterior window the inverse map is verified with the actual complex residues, and its conditioning is quantified (Figs.~\ref{fig:inverseTest} and \ref{fig:exteriorPrime}). (5) Under an additional equal-entropy-step postulate, the area spacing probes an interval average of the same response, and the reconstructed family obeys an exact horizon first-law identity. (6) The gap structure and the leading Kretschmann--Ricci relation persist for a logarithmically corrected background, which can be obtained within a single microcanonical ensemble from a boson--fermion arithmetic gas, and the residue expansion underlying all numerics is validated against the exact squarefree count.\\

In the present work we aim to make the arithmetic content of this effective geometry precise. Rather than treating the zero-induced terms as small corrections to be bounded, we follow them through every step of the construction, from the partition function to the entropy, from the entropy to the lapse, and from the lapse to coordinate-invariant curvature, and we ask which pieces of arithmetic information survive each step. We then ask whether the process can be reversed, that is, whether the weighted distribution of prime powers can be recovered from the curvature modes alone, and at what cost in numerical stability. Throughout, we separate statements that are exact identities of the finite-mode model from those that rely on the Riemann hypothesis, on a distributional limit, or on additional physical postulates, and we support each numerical claim with an explicit check against the exact arithmetic data. Curvature invariants are the natural carriers for this purpose: unlike metric components they do not depend on coordinates, and unlike thermodynamic quantities defined only on the horizon they are defined at every exterior radius, so that a radial curvature profile can store spectral information.

Within the model the curvature terms are nonperturbative in $\hbar$, and their interpretation as black-hole curvature corrections is conditional on the assumed energy--area map and on the entropy--geometry prescription. We do not claim a microscopic derivation of black-hole entropy from number theory, nor a gravitational route to the primes; our aim is to show, within a controlled effective model, how a known arithmetic spectrum is encoded in curvature and how faithfully it can be decoded. We state the limitations of each step explicitly.

The present paper is organized as follows. Section~\ref{sec:primes} reviews the formula linking the zeros to the primes, and Sec.~\ref{sec:smoothing} constructs the Gaussian-smoothed microcanonical count of the squarefree gas, isolates its zero residues, and validates the expansion against the exact squarefree count.
Section~\ref{sec:geometry} maps the entropy to the metric and derives the exact pair-gap identity for the lapse perturbation; it also explains why the canonical ensemble, whose energy fluctuations are of the order of the energy itself, erases the zero oscillations, so that the microcanonical ensemble is required.
Sections~\ref{sec:ricci} and \ref{sec:kretschmann} derive the curvature responses and establish the validity range of the linearization.
Section~\ref{sec:spectra} shows how curvature intensity spectra resolve zero-ordinate gaps and long-lag correlations recover the ordinates themselves, with Poisson and smoothing controls.
Section~\ref{sec:quantization} discusses an information-based area spectrum and the horizon first law.
Section~\ref{sec:inverse} develops the inverse transfer and reconstructs the prime-power comb, its integrated weights, and the Chebyshev staircase, while Sec.~\ref{sec:conditioning} tests the inversion in the black-hole exterior and quantifies its conditioning.
Section~\ref{sec:log} examines a logarithmically corrected background.
We discuss the limitations in Sec.~\ref{sec:discussion} and conclude in Sec.~\ref{sec:conclusion}.
Unless stated otherwise, we use units $\hbar=c=k_{\rm B}=1$, so that $\lp^2=G$.

\section{How the primes determine the zero spectrum}
\label{sec:primes}

For complex $s$ with $\Re s>1$ the Euler product in Eq.~(\ref{eq:euler}) holds with $\beta$ replaced by $s$, and logarithmic differentiation gives the Dirichlet series
\begin{equation}
 -\frac{\z'(s)}{\z(s)}=\sum_{n\ge2}\frac{\Lambda(n)}{n^s}=\sum_p\sum_{k\ge1}\frac{\ln p}{p^{ks}},
 \label{eq:vonmangoldt}
\end{equation}
where the von Mangoldt function is $\Lambda(p^k)=\ln p$ and vanishes otherwise. The nontrivial zeros $\rho$ enter the explicit formula for the Chebyshev function $\psi(x)=\sum_{n\le x}\Lambda(n)$~\cite{Riemann1859,vonMangoldt,Edwards,Titchmarsh},
\begin{equation}
 \psi_0(x)=x-\sum_\rho\frac{x^\rho}{\rho}-\ln(2\pi)-\frac12\ln\!\left(1-x^{-2}\right),
 \label{eq:explicit}
\end{equation}
valid for $x>1$ with the zero sum taken symmetrically in $|\Im\rho|$; at prime powers $\psi_0$ denotes the midpoint of the jump. The ordinates $\gamma$ of the zeros therefore encode the fluctuations of weighted prime-power counts. For the squarefree partition function $Z_{\rm F}(s)=\z(s)/\z(2s)$, every nontrivial zero $\rho$ produces a pole at $s=\rho/2$, transferring the same ordinates to the arithmetic entropy. Up to this point everything is standard analytic number theory; only the subsequent geometric interpretation is model dependent.

\section{Smoothed microcanonical count and zero residues}
\label{sec:smoothing}

The bosonic and squarefree partition functions are
\begin{equation}
 Z_{\rm B}(s)=\z(s),\qquad Z_{\rm F}(s)=\frac{\z(s)}{\z(2s)},\qquad \Re s>1.
 \label{eq:part}
\end{equation}
The microcanonical entropy of the squarefree gas is the logarithm of its cumulative state count, $\Omega_{\rm F}(E)=\sum_{n\le e^E}\mu^2(n)$~\cite{JusufiAnand}, where $\mu$ is the M\"obius function. Since $\Omega_{\rm F}$ is a step function, its logarithm and derivatives require a smoothing prescription. We convolve it with a normalized Gaussian of width $\sigma>0$,
\begin{equation}
 \Omega_\sigma(E)=\sum_{n\ge1}\mu^2(n)\,\frac12\operatorname{erfc}\!\left(\frac{\ln n-E}{\sqrt2\,\sigma}\right),
 \label{eq:rho}
\end{equation}
which converges for every finite $E$ and has the exact inverse-Laplace representation
\begin{equation}
 \Omega_\sigma(E)=\frac1{2\pi i}\int_{c-i\infty}^{c+i\infty}\frac{\z(s)}{s\,\z(2s)}\,e^{sE+\sigma^2s^2/2}\,\dd s,\qquad c>1.
 \label{eq:laplace}
\end{equation}
The Gaussian factor $e^{-\sigma^2(\Im s)^2/2}$ guarantees absolute convergence. The pole at $s=1$ supplies the leading count $\Omega_{\rm lead}=(6/\pi^2)e^{E+\sigma^2/2}$, and the pole at $s=0$ an additive constant.

Let $\rho_j=\tfrac12+i\gamma_j$, $j=1,\ldots,N$, denote the first $N$ zeros with positive ordinate; their simplicity and location on the critical line are covered by the rigorous verification of Ref.~\cite{PlattTrudgian}. Near $s=\rho_j/2$ one has $\z(2s)\simeq2\z'(\rho_j)(s-\rho_j/2)$, so the residue of the integrand is
\begin{equation}
 B_j(E,\sigma)=\frac{\z(\rho_j/2)}{\rho_j\,\z'(\rho_j)}\exp\!\left(\frac{\rho_j E}{2}+\frac{\sigma^2\rho_j^2}{8}\right).
 \label{eq:Bj}
\end{equation}
Since $\z(s^*)=\z(s)^*$, there is a conjugate pole at $s=\rho_j^*/2$ with residue $B_j^*$, and each pair contributes the real oscillation $2\Re B_j$. Summing the first $N$ pairs and dividing by $\Omega_{\rm lead}$ gives the zero-residue component of the relative smoothed count,
\begin{equation}
 \frac{\Omega_{{\rm zero},N}(E)}{\Omega_{\rm lead}(E)}=e^{-3E/4}\,\Re\sum_{j=1}^{N}c_j(\sigma)\,e^{i\gamma_j E/2},
 \label{eq:osc}
\end{equation}
with complex weights
\begin{equation}
 c_j(\sigma)=\frac{\pi^2}{3}\,\frac{\z(\rho_j/2)}{\rho_j\,\z'(\rho_j)}\exp\!\left[\sigma^2\!\left(\frac{\rho_j^2}{8}-\frac12\right)\right].
 \label{eq:weight}
\end{equation}
The coefficient $c_j$ already includes the conjugate-pair factor of two. For $\sigma\to0$ these are the coefficients $b_ne^{i\varphi_n}$ of Ref.~\cite{JusufiAnand}. Writing $c_j=|c_j|e^{i\phi_j}$ makes each real mode explicit, $\Re[c_je^{i\gamma_jE/2}]=|c_j|\cos(\gamma_jE/2+\phi_j)$. Because $\Re\rho_j^2=\tfrac14-\gamma_j^2$, the factor $e^{-\sigma^2\gamma_j^2/8}$ damps high ordinates.

The smoothing is not merely technical. At $\sigma=0$, $|c_j|\simeq0.33$, $0.016$, and $0.0059$ for $j=1$, $48$, and $96$, whereas the derivative-weighted factor $|a_j^3c_j|$ that controls the curvature [Eq.~(\ref{eq:Rlead}) below] grows from $1.2\times10^2$ to $8.9\times10^3$ over the same range. The unsmoothed curvature response is thus dominated by ever higher ordinates. The width $\sigma$ plays the role of the energy resolution of a coarse-grained microcanonical ensemble, corresponding to an area resolution $\Delta A\sim4G\sigma$. It enters only the amplitudes and a small phase shift $\sigma^2\gamma_j/8$; the mode frequencies are independent of $\sigma$, although the weights can shift the maxima of overlapping peaks.

Equations~(\ref{eq:osc}) and (\ref{eq:weight}) describe only the selected zero residues. A reconstruction of the full count must also include the $s=0$ term, of relative size $(\pi^2/6)e^{-E-\sigma^2/2}$, the poles at the trivial zeros of $\z(2s)$, and the contour remainder. The $s=0$ term is smooth in $E$. Its contribution to the Ricci response is below $3\times10^{-5}$ of the maximal zero-induced response in the window of Fig.~\ref{fig:gaps}(b), below $3\times10^{-4}$ for $7\le\tau\le18.5$, and below $10^{-3}$ immediately outside the horizon. We checked Eq.~(\ref{eq:osc}) against the exact squarefree integers up to $e^{14.2}$. With $\sigma=0.12$ the residue sum reproduces the oscillatory part of $\Omega_\sigma/\Omega_{\rm lead}$ to better than $10^{-4}$ of its amplitude scale $e^{-3E/4}\sum_j|c_j|$ for $9\le E\le13$. Using the smoothed density $\dd\Omega_\sigma/\dd E$ (a Boltzmann-type entropy) instead of the cumulative (Gibbs) count would multiply each $c_j$ by $\rho_j/2$. This leaves all frequencies, the envelope, and every identity below unchanged while shifting weight toward higher zeros; the density version agrees with the exact integers to better than $10^{-5}$. We follow Ref.~\cite{JusufiAnand} and use the cumulative count.

At first order in the fractional correction, the contribution of the first $N$ zero pairs to $S=\ln\Omega_\sigma$ is
\begin{equation}
 \delta S_\zeta(E)\simeq\varepsilon\,e^{-3E/4}\sum_{j=1}^{N}|c_j(\sigma)|\cos\!\left(\frac{\gamma_j E}{2}+\phi_j\right),
 \label{eq:dSmodes}
\end{equation}
where $\varepsilon$ is a bookkeeping amplitude; the literal residue normalization is $\varepsilon=1$. We suppress $\varepsilon$ in the linear responses except where absolute amplitudes matter, and write $\delta S\equiv\delta S_\zeta$.

\section{Transfer from entropy to geometry}
\label{sec:geometry}

To find the effective arithmetic model for the black hole geometry, we adopt the minimal energy--area map of Ref.~\cite{JusufiAnand} and the entropy--geometry relation
\begin{equation}
 f(r)=1-\frac{4\pi M}{S'(r)},
 \label{eq:EGmap}
\end{equation}
which follows from the horizon first law in the framework of Refs.~\cite{AnandMatter,AnandTopo}, for the static line element $\dd s^2=-f\,\dd t^2+f^{-1}\dd r^2+r^2\dd\Omega^2$. On the canonical branch the expansion near the pole at $\beta=1$ gives $S_{\rm can}(E)=E+\ln E+O(1)$, with $E$ the mean gas energy. Logarithmic corrections of this form are generic, although their coefficient depends on the underlying theory and on the ensemble~\cite{KaulMajumdar,Carlip,Sen}; retaining it yields $f=1-2GMr/(r^2+\ell_\zeta^2)$~\cite{JusufiAnand}.

The two ensembles are not equivalent for the arithmetic gas. Near $\beta=1$, $\ln Z_{\rm F}\simeq-\ln(\beta-1)$, so the mean energy $E=1/(\beta-1)$ and its variance $\Delta E^2=\partial_\beta^2\ln Z_{\rm F}=E^2$ are of the same order. The Legendre transform therefore differs from the microcanonical entropy by the fluctuation term $\tfrac12\ln(2\pi\Delta E^2)\simeq\ln E$, which is the origin of the canonical logarithm. The same fluctuations act as an energy smoothing of width $\Delta E\sim E$, which suppresses each zero mode by roughly $\exp(-\gamma_j^2E^2/8)$. Accordingly, $\ln Z_{\rm F}$ is analytic on the real axis $\beta>1$, and $S_{\rm can}$ contains no oscillatory terms: the zeros shape it only through smooth contributions. The zero oscillations are a fine structure of the microcanonical count that only an ensemble with sharp energy can resolve. For an isolated Schwarzschild black hole, whose heat capacity is negative, the microcanonical ensemble is also the natural thermodynamic description.

 The oscillations studied here come from the poles of $Z_{\rm F}$ at $s=\rho_j/2$ in the microcanonical inversion, whose leading entropy is $E+\ln(6/\pi^2)+\sigma^2/2$. On this branch
\begin{equation}
 E=\frac{A}{4G}=\frac{\pi r^2}{G},\qquad S_0(r)=\frac{\pi r^2}{G}+\text{const},
 \label{eq:entropy}
\end{equation}
and Eq.~(\ref{eq:EGmap}) gives
\begin{equation}
 f_0(r)=1-\frac{2GM}{r},\qquad \delta f(r)=P(r)\,\frac{\dd\delta S}{\dd E}+O(\delta S^2),
 \label{eq:geom}
\end{equation}
with $P(r)=2GM/r$, equivalently $\delta f=(G^2M/\pi r^2)\,\delta S'(r)$. The background is Schwarzschild with horizon $r_+=2GM$; the analysis below concerns its exterior.

Restoring units, $\lp^2=G\hbar/c^3$ and $E=A/(4\lp^2)$. The zero-induced terms carry the envelope $e^{-3E/4}=\exp[-3Ac^3/(16G\hbar)]$, which vanishes faster than any power of $\hbar$, and phases $\gamma_jA/(8\lp^2)$ that oscillate on the Planck scale. They are therefore nonperturbative in $\hbar$ and have no classical counterpart. By contrast, the canonical logarithmic correction is perturbative, $\ell_\zeta^2=\alpha\lp^2/\pi\propto\hbar$, and is absent on the branch considered here. The curvature responses derived below are coordinate-invariant imprints of these entropy corrections on the effective geometry, not fluctuations about it.

For the $N$-zero contribution, the envelope-stripped geometric response is
\begin{equation}
 h_N(E)\equiv\frac{e^{3E/4}\,\delta f_N(r)}{P(r)}=\Re\sum_{j=1}^N d_j\,e^{i\gamma_j E/2},
 \label{eq:h}
\end{equation}
with coefficients fixed by the arithmetic input,
\begin{equation}
 d_j=a_jc_j(\sigma),\qquad a_j\equiv-\frac34+\frac{i\gamma_j}{2}.
 \label{eq:d}
\end{equation}
Neither frequencies nor relative amplitudes are fit parameters; only the overall normalization $\varepsilon$ is conventional. A convenient positive-frequency completion of this real response is $h_N^+(\tau)=\sum_{j\le N}d_je^{i\gamma_j\tau}$, with the dimensionless area variable
\begin{equation}
 \tau\equiv\frac{E}{2}=\frac{A}{8G}=\frac{\pi r^2}{2G},
 \label{eq:tau}
\end{equation}
which is not a physical time. Its intensity $I_N(\tau)=|h_N^+(\tau)|^2$ is a well-defined mathematical diagnostic, but not itself a measured curvature correlator. Indeed, since $h_N=\Re h_N^+$,
\begin{equation}
 h_N^2=\tfrac12|h_N^+|^2+\tfrac12\Re\bigl[(h_N^+)^2\bigr],
 \label{eq:hsq}
\end{equation}
the analytic-signal intensity retains only the difference frequencies $\gamma_m-\gamma_n$, whereas the real square also contains the sum frequencies $\gamma_m+\gamma_n$. Let $W_L(x)=e^{-x^2/(2L^2)}/(\sqrt{2\pi}L)$ be a normalized window, define the detuning $\Omega_{mn}(\nu)\equiv\nu-(\gamma_m-\gamma_n)$, and set
\begin{equation}
 \mathcal P_{N,L}(\nu;\tau_0)=\int_{-\infty}^{\infty}\dd\tau\,W_L(\tau-\tau_0)\,I_N(\tau)\,e^{-i\nu\tau}.
 \label{eq:Pdef}
\end{equation}
Direct expansion and the Gaussian Fourier integral give the exact pair-gap transfer identity
\begin{equation}
 \mathcal P_{N,L}(\nu;\tau_0)=\sum_{m,n=1}^N d_m d_n^*\,e^{-L^2\Omega_{mn}^2/2-i\Omega_{mn}\tau_0}.
 \label{eq:main}
\end{equation}
For finite $N$ and $L>0$ this identity requires no statistical conjecture. The diagonal terms peak at $\nu=0$; the off-diagonal terms carry zero-ordinate differences weighted by $d_md_n^*$. Because these weights are complex, the transform is not a positive gap density.

\section{Ricci response: exact linear transfer}
\label{sec:ricci}

For the static ansatz, with primes denoting derivatives with respect to the areal radius, the scalar curvature is
\begin{equation}
 R[f]=-f''-\frac4r f'+\frac{2(1-f)}{r^2}.
 \label{eq:Rdef}
\end{equation}
The Schwarzschild background has $R_0=0$. Since Eq.~(\ref{eq:Rdef}) is affine in $f$, its variation contains no higher powers of $\delta f$,
\begin{equation}
 \delta R=-\delta f''-\frac4r\,\delta f'-\frac{2\,\delta f}{r^2}.
 \label{eq:Rlinear}
\end{equation}
Each zero contributes $\delta f_j=d_jP(r)e^{a_jE(r)}$, with $E'=2\pi r/G$ and $E''=2\pi/G$. For a general transfer function the two radial derivatives produce a term $-(P''+4P'/r+2P/r^2)$, a term linear in $a_j$, and a term $-a_j^2E'^2P$. For $P=2GM/r$ the first vanishes identically, reflecting the fact that a constant shift of $\dd\delta S/\dd E$ merely renormalizes the Schwarzschild mass. The remaining terms combine into
\begin{equation}
 \delta R_N(r)=e^{-3E/4}\,\Re\sum_{j=1}^N d_j\,\mathcal T_j(r)\,e^{i\gamma_jE/2},
 \label{eq:Rtransfer}
\end{equation}
where each mode carries the radial curvature weight
\begin{equation}
 \mathcal T_j(r)=-\frac{4\pi M}{r}\,a_j\bigl(3+2a_jE\bigr).
 \label{eq:Tj}
\end{equation}
This result is exact for the prescribed finite-mode $\delta f_N$, although $\delta f_N$ itself follows from linearizing Eq.~(\ref{eq:EGmap}). The factors of $a_j$ show that differentiation of the metric does not erase the arithmetic phases; it adds predictable, frequency-dependent weights. Since $d_ja_j^k=a_j^{k+1}c_j$, Eq.~(\ref{eq:Rtransfer}) can be written entirely in terms of entropy derivatives,
\begin{equation}
 \delta R=-\frac{4\pi M}{r}\left(3\,\frac{\dd^2\delta S}{\dd E^2}+2E\,\frac{\dd^3\delta S}{\dd E^3}\right),
 \label{eq:Rlead}
\end{equation}
exactly for any finite $N$, with $\delta S$ truncated to the same modes. For $|a_j|E\gg1$ the second term dominates: dropping the first changes $\delta R$ by at most $0.6\%$ (relative to $\max|\delta R|$) for $7\le\tau\le18.5$, and by $0.15\%$ in the window of Fig.~\ref{fig:gaps}(b). The Ricci scalar thus measures the third entropy derivative. The Gaussian factor damps high ordinates, but control of the infinite residue sum would also require bounds on $1/\z'(\rho_j)$.

If one additionally imposes the Einstein trace equation with vanishing cosmological constant, $R=-8\pi G\,T^\mu{}_\mu$, the curvature oscillation can be described as an effective trace perturbation $\delta T^\mu{}_\mu=-\delta R/(8\pi G)$. This is the trace of the effective matter sector of entropic origin constructed in Ref.~\cite{AnandMatter}; here it remains a bookkeeping interpretation, not a stress tensor derived from an action or a quantum state.

\section{Kretschmann response and validity of the linearization}
\label{sec:kretschmann}

The complementary quadratic invariant for the same line element is
\begin{equation}
 \mathcal K[f]=(f'')^2+\frac{4(f')^2}{r^2}+\frac{4(1-f)^2}{r^4}.
 \label{eq:Kdef}
\end{equation}
Writing $f=f_0+\delta f$ gives the first variation
\begin{equation}
 \delta\mathcal K=2f_0''\,\delta f''+\frac{8f_0'}{r^2}\,\delta f'-\frac{8(1-f_0)}{r^4}\,\delta f+O(\delta f^2),
 \label{eq:Klinear}
\end{equation}
where the omitted terms are exactly $(\delta f'')^2+4(\delta f')^2/r^2+4\delta f^2/r^4$. On the Schwarzschild background, $f_0'=2GM/r^2$, $f_0''=-4GM/r^3$, and $\mathcal K_0=48G^2M^2/r^6$. Elementary differentiation of $\delta f_j=d_jPe^{a_jE}$ then yields
\begin{equation}
 \delta\mathcal K_N(r)=e^{-3E/4}\,\Re\sum_{j=1}^N d_j\,\mathcal Q_j(r)\,e^{i\gamma_j E/2},
 \label{eq:Ktransfer}
\end{equation}
with weight
\begin{equation}
 \mathcal Q_j(r)=-\frac{32G^2M^2}{r^6}\bigl(3-3a_jE+2a_j^2E^2\bigr),
 \label{eq:Qj}
\end{equation}
or, equivalently,
\begin{equation}
 \delta\mathcal K=-\frac{32G^2M^2}{r^6}\left(3\frac{\dd\delta S}{\dd E}-3E\frac{\dd^2\delta S}{\dd E^2}+2E^2\frac{\dd^3\delta S}{\dd E^3}\right).
 \label{eq:Kentropy}
\end{equation}
We have verified Eqs.~(\ref{eq:Tj}) and (\ref{eq:Qj}) symbolically. Comparing the leading terms of Eqs.~(\ref{eq:Rlead}) and (\ref{eq:Kentropy}) gives $\mathcal Q_j=-2f_0''\,\mathcal T_j\,[1+O(1/|a_j|E)]$, hence
\begin{equation}
 \delta\mathcal K\simeq-2f_0''\,\delta R=\frac{8GM}{r^3}\,\delta R.
 \label{eq:KRlead}
\end{equation}
The maximal deviation is $1.4\%$ for $7\le\tau\le18.5$ and $1.0\%$ for $12\le\tau\le76$. The positive factor $8GM/r^3$ gives both responses the same leading phase at large area.

The linear truncation in Eq.~(\ref{eq:Klinear}) requires $\varepsilon|\delta f''|\ll|f_0''|$, which is more restrictive than $|\delta f|\ll1$ because $\delta f''\sim(a_jE')^2\delta f$. As a benchmark we take Planck units $G=1$, $M=0.9$ ($r_+=1.8$), $N=24$, $\sigma=0.12$, and the literal normalization $\varepsilon=1$. Then $|\delta f|\le1.1\times10^{-3}$ and $|\delta S'/S_0'|\le1.1\times10^{-3}$ for $r_+\le r\le3.4$, so the metric linearization is controlled. However, $|\delta f''/f_0''|$ reaches $30$ for $r_+\le r\le2.1$ and $2.0$ for $7\le\tau\le18.5$. The first-order Kretschmann response therefore requires $\varepsilon\ll0.03$ near the horizon; at $\varepsilon=10^{-5}$ the ratio is below $3\times10^{-4}$. The Ricci operator is linear in the lapse, but its use still relies on the linearization of the entropy--geometry map.

\section{Curvature spectra: zero-ordinate gaps and ordinates}
\label{sec:spectra}

The envelope-stripped positive-frequency responses of the two invariants are
\begin{equation}
 X_I^+(\tau)=\sum_{j=1}^N b_j^I(\tau)\,e^{i\gamma_j\tau},\qquad I=R,\mathcal K,
 \label{eq:curvX}
\end{equation}
where $b_j^R=d_j\mathcal T_j(r(\tau))$ and $b_j^{\mathcal K}=d_j\mathcal Q_j(r(\tau))$. They are analytic completions of the real curvature responses, $\delta R=e^{-3E/4}\Re X_R^+$ and $\delta\mathcal K=e^{-3E/4}\Re X_{\mathcal K}^+$, and must not be confused with their squares or with quantum expectation values. Unlike the constant weights in Eq.~(\ref{eq:main}), the curvature weights $b_j^I(\tau)$ depend on area.

For a finite exterior interval $[\tau_{\min},\tau_{\max}]$ with $\tau_{\min}>\tau_+$, define the windowed intensity transform
\begin{equation}
 \mathcal P_I(\nu)=\int_{\tau_{\min}}^{\tau_{\max}}\dd\tau\,W_L(\tau-\tau_0)\,|X_I^+(\tau)|^2e^{-i\nu\tau}.
 \label{eq:PIdef}
\end{equation}
Substitution of Eq.~(\ref{eq:curvX}) gives the exact finite-mode identity
\begin{equation}
 \mathcal P_I(\nu)=\sum_{m,n\le N}\int_{\tau_{\min}}^{\tau_{\max}}\!\dd\tau\,W_L(\tau-\tau_0)b_m^I(\tau)\,b_n^I(\tau)^*\,e^{-i\Omega_{mn}(\nu)\tau}
 \label{eq:bothkernel}
\end{equation}
The Fourier content of the curvature intensity is therefore organized by the gaps $\gamma_m-\gamma_n$, with radial weights distinguishing $R$ from $\mathcal K$. If $L|\partial_\tau\ln b_j^I|\ll1$ over the effective window, the weights may be frozen at $\tau_0$; if, in addition, both endpoints lie several widths from $\tau_0$, the limits may be extended to infinity with a Gaussian-tail error, giving
\begin{equation}
 \mathcal P_I(\nu)\simeq\sum_{m,n\le N}b_m^I(\tau_0)\,b_n^I(\tau_0)^*\,e^{-L^2\Omega_{mn}^2/2-i\Omega_{mn}\tau_0}.
 \label{eq:bothapprox}
\end{equation}
A pair gap is resolved only when its separation from neighboring gaps exceeds the Fourier width $\sim1/L$. A large $L$ improves gap resolution but worsens the frozen-weight approximation, and both conditions must hold simultaneously; Eq.~(\ref{eq:bothkernel}) remains exact when no such window exists.

\begin{figure}[tbp]
 \includegraphics[width=\columnwidth]{fig1_ricci_gaps.pdf}
 \caption{Arithmetic imprint in the Ricci response for $G=1$, $M=0.9$ ($r_+=1.8$), $N=24$, and $\sigma=0.12$. (a)~Envelope-stripped Ricci correction $e^{3E/4}\delta R$, normalized to unit maximum on $r_+\le r\le3$. With $\varepsilon=10^{-5}$ the unstripped amplitude obeys $|\varepsilon\,\delta R|\le1.7\times10^{-4}\,\lp^{-2}$ on this range. (b)~Modulus of the Gaussian-windowed Fourier transform of the off-diagonal Ricci intensity, Eq.~(\ref{eq:bothkernel}) with the diagonal $m=n$ terms subtracted, evaluated with the full $r(\tau)$ dependence on $12\le\tau\le76$, $\tau_0=44$, $L=8$. Circles mark local maxima above $8\%$ of the maximum; the five strongest are labeled by their dominant gap. The spectrum is normalized to its maximum.}
 \label{fig:gaps}
\end{figure}

Figure~\ref{fig:gaps} illustrates these statements for the Ricci response. Panel~(a) strips the common factor $e^{-3E/4}$, which otherwise dominates the radial dependence, and shows that the real Ricci scalar oscillates with radius; the overall amplitude remains model dependent. Panel~(b) uses the full weights $b_j^R(\tau)$ in Eq.~(\ref{eq:bothkernel}), so it does not rely on the frozen-weight approximation. Because the Gaussian damping $e^{-\sigma^2\gamma_j^2/8}$ competes with the derivative factors $a_j^2E'^2$, the weights $|b_j^R|$ are largest for $j=2,5,1,3,6$, and only nine modes carry more than $10\%$ of the maximal weight. With $1/L=0.125$ smaller than the separation of almost all appreciably weighted gaps, each of the $22$ peaks with $\nu<25$ lies within $0.05$ of a single dominant gap. The strongest are $\gamma_5-\gamma_2=11.91$, $\gamma_2-\gamma_1=6.89$, $\gamma_3-\gamma_2=3.99$, $\gamma_5-\gamma_3=7.92$, and $\gamma_5-\gamma_1=18.80$. For a narrower window, $L\simeq2$, neighboring gaps such as $\gamma_2-\gamma_1=6.89$ and $\gamma_6-\gamma_4=7.16$ merge, and the merged maxima are displaced by interference of the complex weights. The interval $[\tau_0-4L,\tau_0+4L]=[12,76]$ lies entirely outside the horizon at $\tau_+=2\pi GM^2\simeq5.09$, and the frozen-weight parameter $L/(2\tau_0)\simeq0.09$ is small. By the identity~(\ref{eq:bothkernel}), any input spectrum produces peaks at its own pairwise gaps. We confirmed this with Poisson-spacing surrogates having the same mean spacing and the same index-assigned residue coefficients, which give peaks of comparable height at their own gaps. Such surrogates are sensitivity diagnostics, not physically meaningful alternative zeta spectra; they show that the intensity spectrum identifies the gaps of the input set but does not test their statistics.

Varying the smoothing over $0.06\le\sigma\le0.15$ with all other parameters fixed changes the number of resolved peaks with $\nu<25$ from $47$ to $14$, as more or fewer modes acquire appreciable weight; the dominant modes shift toward higher $j$ as $\sigma$ decreases. Every peak remains within $0.12$ of a dominant gap, which is comparable to the Fourier width $1/L$.

The ordinates themselves appear in correlations at long lag. Define the deterministic two-area correlation
\begin{equation}
 C_I(\Delta)=\int_{\tau_{\min}}^{\tau_{\max}}\dd\tau\,W_L(\tau-\tau_0)\,X_I^+(\tau+\Delta)\,X_I^+(\tau)^*
 \label{eq:lagcorr}
\end{equation}
and its windowed lag spectrum
\begin{equation}
 \mathcal S_I(\omega)=\int\dd\Delta\,W_{L'}(\Delta-\Delta_0)\,C_I(\Delta)\,e^{-i\omega\Delta}.
 \label{eq:lagspec}
\end{equation}
Freezing the weights as above gives
\begin{equation}
\begin{split}
 C_I(\Delta)\simeq{}&\sum_{m,n\le N}b_m^I(\tau_0{+}\Delta)\,b_n^I(\tau_0)^*\,e^{i\gamma_m\Delta}\\
 &\times e^{-L^2(\gamma_m-\gamma_n)^2/2+i(\gamma_m-\gamma_n)\tau_0},
\end{split}
\end{equation}
so for $L|\gamma_m-\gamma_n|\gg1$ only the diagonal survives and $|\mathcal S_I(\omega)|$ peaks at $\omega=\gamma_m$ with heights $|b_m^I(\tau_0+\Delta_0)\,b_m^I(\tau_0)|$. Figure~\ref{fig:lag} evaluates Eqs.~(\ref{eq:lagcorr}) and (\ref{eq:lagspec}) with the full radial weights. The six visible peaks lie within $0.005$ of $\gamma_1,\ldots,\gamma_6$, and their relative heights agree with the predicted weights to three decimal places. A connected quantum correlator would require a state and an operator representing curvature, neither of which is provided here, and a single finite window cannot be interpreted as an ensemble average.

\begin{figure}[tbp]
 \includegraphics[width=\columnwidth]{fig2_lag_spectrum.pdf}
 \caption{Long-lag spectrum $|\mathcal S_R(\omega)|$ of the Ricci correlation, Eqs.~(\ref{eq:lagcorr}) and (\ref{eq:lagspec}), for the parameters of Fig.~\ref{fig:gaps} with $12\le\tau\le76$, $\tau_0=44$, $L=8$, lag window $\Delta_0=30$, $L'=6$, and $6\le\Delta\le54$. Circles show the frozen-weight prediction $|b_j^R(\tau_0+\Delta_0)\,b_j^R(\tau_0)|$ at $\omega=\gamma_j$. Both are normalized to the largest value.}
 \label{fig:lag}
\end{figure}

For comparison, the connected two-point function of the unfolded GUE sine process is $R_{2,c}(u)=-[\sin(\pi u)/(\pi u)]^2$~\cite{Montgomery,Mehta}. Neither the Riemann hypothesis (RH) nor the identities above imply that the weighted geometric signal converges to this kernel. With only about nine appreciably weighted modes, the signal is far too short for a local pair-correlation statistic. Establishing a universal limit would require control of the arithmetic weights, local unfolding, window scaling, and the pair-correlation conjecture.

\section{Entropy-step area spectrum and the first law}
\label{sec:quantization}

We now ask whether the same arithmetic frequencies can imprint an information-based area spectrum. This requires a separate quantization hypothesis, since the classical entropy--geometry map does not supply an area operator. The leading result $S_{\rm BH}=A/(4G)$ corresponds to an information capacity $N_{\rm bit}=S_{\rm BH}/\ln2$~\cite{Bekenstein1973,Hawking1975,BekensteinMukhanov}, and two inequivalent choices are possible. Promoting $E_n=\ln n$ to an operator relation $\hat A=4G\hat H_{\rm ar}$ would yield $A_n=4G\ln n$ and $\Delta A_n=4G\ln(1+1/n)$, with $A_n=\sum_pa_p(4G\ln p)$ by unique factorization. The subsector $n=2^k$ has equal gaps $4G\ln2$, but a single occupation state $|2^k\rangle$ is not equivalent to $k$ independent qubits. This arithmetic operator postulate is distinct from the information-step hypothesis considered next.

Impose equally spaced entropy levels, $S(A_k)=k\ln q$ with integer $q\ge2$~\cite{Bekenstein1974,BekensteinMukhanov,Hod,Maggiore}; we take $q=2$. On a large-area branch with $\dd S/\dd A>0$ this defines a locally unique sequence of areas. For $S(A)=A/(4G)+\text{const}+\delta S_\zeta(A)$ the exact spacing is
\begin{equation}
 \Delta A_k=4G\ln2-4G\bigl[\delta S_\zeta(A_k)-\delta S_\zeta(A_{k-1})\bigr],
 \label{eq:levelresult}
\end{equation}
with the finite-mode residue model
\begin{equation}
 \delta S_\zeta(A)=\varepsilon\,e^{-3A/(16G)}\,\Re\sum_{j=1}^{N}c_j(\sigma)\,e^{i\gamma_j A/(8G)}.
 \label{eq:quantS}
\end{equation}
Each mode enters through the difference of its values at the two endpoints, not through a local derivative. Across one unperturbed step even the first mode advances by $\gamma_1\ln2/2\simeq4.90$\,rad, so a derivative evaluated at one endpoint would misestimate the correction. In a continuous interpolation the phase differences give beat periods $4\pi/(|\gamma_m-\gamma_n|\ln2)$ in the bit-count variable $A/(4G\ln2)$. Defining the normalized entropy response
\begin{equation}
 \mathcal F_\zeta(A)\equiv4G\,\frac{\dd\delta S_\zeta}{\dd A}=\varepsilon\,e^{-3A/(16G)}\,\Re\sum_{j=1}^N d_j\,e^{i\gamma_j A/(8G)},
 \label{eq:Fzeta}
\end{equation}
the linearized geometry obeys $\delta f(r)=P(r)\,\mathcal F_\zeta(4\pi r^2)$, and the entropy-step postulate yields the exact identity
\begin{equation}
 \frac{4G\ln2}{\Delta A_k}-1=\frac{1}{\Delta A_k}\int_{A_{k-1}}^{A_k}\mathcal F_\zeta(A)\,\dd A.
 \label{eq:consistency}
\end{equation}
The level spacing thus probes the interval average of the same response that enters the metric perturbation pointwise. This relation uses the entropy-step postulate and the classical radial continuation $r=\sqrt{A/(4\pi)}$; the shared phases follow from a common entropy prescription, not from a derived area operator.

Following Ref.~\cite{AnandMatter}, let $S(r)$ be any differentiable entropy function independent of $M$ at fixed couplings, with $S'(r_h)>0$ and a simple outer horizon of $f(r)=1-4\pi M/S'(r)$. The horizon condition $f(r_h)=0$ fixes
\begin{equation}
 M(r_h)=\frac{S'(r_h)}{4\pi},\qquad T_{\rm sg}=\frac{f'(r_h)}{4\pi}=\frac{S''(r_h)}{4\pi S'(r_h)}.
 \label{eq:exactthermo}
\end{equation}
At fixed couplings $\dd M=S''(r_h)\dd r_h/(4\pi)$ and $\dd S=S'(r_h)\dd r_h$, so that
\begin{equation}
 \dd M=T_{\rm sg}\,\dd S.
 \label{eq:firstlawexact}
\end{equation}
This algebraic identity holds for the reconstruction ansatz including its finite zero correction, provided $M$ is the thermodynamic energy and $S$ the physical entropy. Because it holds for any $S(r)$, it is built into the reconstruction and provides no independent test of the entropy function~\cite{JusufiAnand}; nor does it follow from, or establish, a covariant gravitational action. For the background, $M(r_h)=r_h/(2G)$ and $T_0=1/(4\pi r_h)$, and with $S_0=\pi r_h^2/G$ direct differentiation verifies Eq.~(\ref{eq:firstlawexact}). For entropy-quantized adjacent levels the transition energy is $\omega_k=M(A_k)-M(A_{k-1})\simeq T(A_k)\ln2$, provided a consistent corrected first law is maintained. Here $T=\dd M/\dd S$ must be computed from the corrected metric and does not generally equal the unperturbed $T_0$. An accompanying dynamical correction must be specified before these transitions can be identified with Hawking emission lines.

\section{Inverse transfer and the prime-power comb}
\label{sec:inverse}

The forward transfer of zero ordinates has an inverse counterpart: can the weighted prime-power distribution be recovered from the curvature modes? For $I=R,\mathcal K$ let $B_j^R=d_j\mathcal T_j$ and $B_j^{\mathcal K}=d_j\mathcal Q_j$, and restore the overall amplitude in the complex, mode-resolved residual
\begin{equation}
 Z_j^I(\tau)=\varepsilon\,e^{-3\tau/2}B_j^I(\tau)\,e^{i\gamma_j\tau}.
 \label{eq:invMode}
\end{equation}
The real residual is $\Re\sum_jZ_j^I$; for $\mathcal K$ the background must first be subtracted and quadratic terms neglected. The positive-frequency completion is supplied by the model; it is not assumed to be the unique Hilbert transform of an arbitrary radial measurement. Whenever $B_j^I\neq0$ and $\varepsilon\neq0$, the inverse transfer gives
\begin{equation}
 U_j^I\equiv\frac{e^{3\tau/2}Z_j^I}{\varepsilon B_j^I}=e^{i\gamma_j\tau}.
 \label{eq:invTransfer}
\end{equation}
The radial polynomials cannot vanish on the exterior: $3+2Ea_j$ has nonzero imaginary part for $E>0$, and $3-3Ea_j+2E^2a_j^2$ vanishes only at $Ea_j=(3\pm i\sqrt{15})/4$, which is incompatible with $\Re(Ea_j)<0$. The residue coefficients must also be nonzero. The normalization removes both phase and amplitude; removing only the common exponential would not suffice.

To identify the object recovered in this way, differentiate Eq.~(\ref{eq:explicit}) in the distributional sense with $x=e^\tau$, pair conjugate zeros, and multiply by $e^{-\tau/2}$. Under RH this gives
\begin{align}
 \mathcal P(\tau)&\equiv e^{\tau/2}-\frac{e^{-\tau/2}}{e^{2\tau}-1}-2\sum_{j\ge1}\cos(\gamma_j\tau)\nonumber\\
 &=\sum_{p}\sum_{k\ge1}\frac{\ln p}{p^{k/2}}\,\delta(\tau-k\ln p),\qquad \tau>0.
 \label{eq:primeComb}
\end{align}
The sum is understood distributionally with symmetric ordinate truncation, not as a pointwise convergent series. The smooth terms arise from the pole and the trivial zeros of $\z$; they are supplied by the explicit formula, not by measured gravitational backgrounds. For finite $N$ we define
\begin{equation}
 \mathcal P_{I,N}(\tau)=e^{\tau/2}-\frac{e^{-\tau/2}}{e^{2\tau}-1}-2\Re\sum_{j=1}^NU_j^I.
 \label{eq:primeInverse}
\end{equation}
Both invariants give the same finite sum exactly in the prescribed linear model. Sakhr, Bhaduri, and van Zyl~\cite{SakhrBhaduriVanZyl} resolved prime-power lines and checked their relative intensities using truncated sums over Riemann zeros. He et al.~\cite{HeFloquet} reconstructed low-lying prime-power peaks using zero ordinates estimated with a driven trapped-ion qubit. Here the normalized zero sum is obtained by dividing out the transfer weights of the model-resolved curvature modes.

In the area variable, $\tau=A/(8G)$ turns Eq.~(\ref{eq:primeComb}) into
\begin{equation}
 \mathcal P(A)=8G\sum_{p}\sum_{k\ge1}\frac{\ln p}{p^{k/2}}\,\delta\bigl(A-8Gk\ln p\bigr),
 \label{eq:areaComb}
\end{equation}
with distinguished radii $r_{p,k}=\sqrt{2Gk\ln p/\pi}$. These labels differ by a factor of two from the operator postulate $A_n=4G\ln n$ because the reconstruction uses the half-ordinate frequencies of the squarefree partition function, not the eigenenergies of the primon gas. Higher prime powers are genuine peaks, not spurious composites. No discrete physical area spectrum is inferred.

\begin{figure*}[tbp]
 \centering
 \includegraphics[width=\textwidth]{fig3_prime_reconstruction.pdf}
 \caption{Emergence of prime-power peaks in the unsmoothed inverse spectrum $\mathcal P_{I,N}$, Eq.~(\ref{eq:primeInverse}), as the number of zero ordinates increases from $N=10$ to $N=1000$. Each panel has its own vertical scale. Markers and faint vertical lines identify the expected labels by power: circles for primes $p$, diamonds for squares $p^2$, and squares for higher powers $p^k$ with $k\ge3$; the values are written above the upper panels. None of these positions enters the spectral sum. Peaks at higher powers are lower because their weight $\ln p/p^{k/2}$ decreases with $k$. The horizontal variable is $x=e^{A/(8G)}=e^{\tau}$. At these small labels the plot is a formal arithmetic illustration, not a controlled exterior-curvature calculation.}
 \label{fig:primeReconstruction}
\end{figure*}

The inverse transfer cancels the Gaussian residue factors exactly for each retained mode. The reconstruction therefore uses a sharp spectral cutoff, without Gaussian filtering or an adjustable peak-shape parameter. The smoothing of the entropy remains essential to its ordinary curvature derivatives: the cancellation in the inverse observable does not justify removing that regularization from the forward geometry. For fixed finite $N$ the arithmetic target is independent of $\sigma$, although the information lost to finite precision in the forward problem depends strongly on it.

Apart from the smooth explicit-formula background, Eq.~(\ref{eq:primeInverse}) is a band-limited oscillatory sum. The largest retained ordinate sets the localization scale $\Delta\tau\sim1/\gamma_N$, i.e., $\Delta A\sim8G/\gamma_N$ or $\Delta x\sim x/\gamma_N$. This is an order-of-magnitude scale rather than a universal full width at half maximum, since neighboring peaks and cutoff sidelobes shift individual maxima. Figure~\ref{fig:primeReconstruction} shows the formation of peaks with increasing bandwidth. At $N=10$ ($\gamma_N\simeq49.8$) only the broad features near the smallest labels are visible. By $N=200$ every prime power below $32$ is resolved, and at $N=1000$ the sidelobes are confined to narrow neighborhoods of the peaks. Not every maximum of a finite sum represents a prime power; the arithmetic identification rests on the limiting distribution, not on pointwise convergence of maxima.

A second, independent prediction concerns integrated weight rather than peak height. For an isolated prime power $q=p^k$, choose a smooth test function supported in a neighborhood of $\ln q$ containing no other prime power and equal to unity there. The distributional limit of its pairing with $\mathcal P_{I,N}$ is
\begin{equation}
 w_{p,k}=\frac{\ln p}{p^{k/2}},
 \label{eq:peakweight}
\end{equation}
or $8Gw_{p,k}$ in the area coordinate. For illustration we integrate over the fixed interval $|\tau-\ln q|\le0.018$ around each of the nine labels $q\le13$; the endpoints avoid other prime powers. These sharp windows are diagnostics of the finite sum, not the smooth test functions of the distributional statement, and their estimates oscillate with the cutoff because of sidelobes. Figure~\ref{fig:weights} compares them with Eq.~(\ref{eq:peakweight}). The mean absolute errors are $0.0775$, $0.0430$, $0.0335$, $0.0105$, $0.0126$, and $0.0023$ for $N=50$, $100$, $200$, $500$, $1000$, and $2000$; the decrease is not monotonic at intermediate cutoffs. The window locations and theoretical weights are used only for validation, not to produce the signal.

\begin{figure}[tbp]
 \includegraphics[width=\columnwidth]{fig4_prime_weights.pdf}
 \caption{Integrated weights of $\mathcal P_{I,N}$ in the fixed windows $|\tau-\ln q|\le0.018$ for $N=50$, $100$, and $1000$ (markers), compared with the exact prime-power weights $\ln p/p^{k/2}$ (horizontal bars). No spectral filter is applied.}
 \label{fig:weights}
\end{figure}

A cumulative observable gives a complementary representation of the same identity. Choose an anchor $0<\tau_a<\ln2$ to avoid the singularity of the smooth terms at $\tau=0$ and define
\begin{equation}
 \Psi_{I,N}(\tau)=\int_{\tau_a}^{\tau}e^{u/2}\,\mathcal P_{I,N}(u)\,\dd u.
 \label{eq:stair}
\end{equation}
Integrating each cosine reproduces the symmetric zero sum of Eq.~(\ref{eq:explicit}) evaluated at both endpoints, so the limiting cumulative distribution is $\psi(e^\tau)$, with the midpoint convention at discontinuities and $\psi(e^{\tau_a})=0$. Each prime power produces a jump $\ln p$, independent of $k$. In the area variable the integral carries the factor $1/(8G)$ and the weight $e^{A/(16G)}$. Figure~\ref{fig:stairs} compares the integrated finite spectrum with the exact staircase; the arithmetic values are not used in the integration.

\begin{figure}[tbp]
 \includegraphics[width=\columnwidth]{fig5_staircase.pdf}
 \caption{Chebyshev staircase reconstructed from the unsmoothed inverse spectrum, Eq.~(\ref{eq:stair}), with anchor $\tau_a=\ln1.8$, for $N=100$ and $N=1000$, compared with the exact $\psi(x)$ (thick gray). The inset magnifies $20\le x\le32$; finite-cutoff oscillations remain near the jumps.}
 \label{fig:stairs}
\end{figure}

\section{Exterior inversion and conditioning}
\label{sec:conditioning}

The numerical examples above separate arithmetic resolution from gravitational validity. Figure~\ref{fig:primeReconstruction} evaluates only the spectral sum in Eq.~(\ref{eq:primeInverse}), and the first peaks appear without inserting prime positions into the calculation. For $M=0.9$ and $G=1$, however, the Schwarzschild exterior requires $\tau>2\pi GM^2\simeq5.09$, or $x\gtrsim162$. Resolving adjacent integer labels there requires $\gamma_N\gtrsim x$, since $\Delta\tau=\ln(1+1/x)\simeq1/x$. Figure~\ref{fig:inverseTest} therefore verifies the inverse map in an exterior window using the actual complex residues at $N=24$, without claiming individually resolved exterior prime peaks. Figure~\ref{fig:exteriorPrime} shows the formal arithmetic target at exterior labels with $N=2000$ ($\gamma_N\simeq2515$). It does not implement the physical curvature transfer for all those modes. Choosing a smaller mass merely to expose the first peaks would push the model further into an uncontrolled Planck-scale regime.

\begin{figure*}[tbp]
 \centering
 \includegraphics[width=\textwidth]{fig6_curvature_inversion.pdf}
 \caption{Exterior inverse-transfer test with $G=1$, $M=0.9$, $N=24$, $\sigma=0.12$, $\varepsilon=10^{-5}$, and $5.15\le\tau\le6.25$. (a)~Raw real residuals $\delta R$ and $\delta\mathcal K$, the latter converted to Ricci units with the leading factor of Eq.~(\ref{eq:KRlead}), both scaled by $\max|\delta R|=1.7\times10^{-4}\,\lp^{-2}$. (b)~Reconstruction $\mathcal P_{I,24}$ from the complex Ricci and first-order Kretschmann modes, each normalized by its own full radial weight; the two agree to machine precision ($\sim10^{-16}$). (c)~Relative inverse gain $\max_k|B_k^I|/|B_j^I|$ at the window midpoint $\tau=5.7$. Agreement in (b) is an algebraic consistency test, not independent extraction from noisy curvature data; the finite bandwidth does not resolve individual exterior prime powers.}
 \label{fig:inverseTest}
\end{figure*}

\begin{figure}[tbp]
 \includegraphics[width=\columnwidth]{fig7_exterior.pdf}
 \caption{Formal unsmoothed arithmetic reconstruction $\mathcal P_{I,N}$ with $N=2000$ ($\gamma_N\simeq2515$) at labels $160\le x\le200$, corresponding to the exterior of the benchmark black hole. Markers as in Fig.~\ref{fig:primeReconstruction}; the only higher power in this range is $169=13^2$, whose peak has about half the height of the neighboring prime peaks. The finite cutoff and the rapidly suppressed physical mode amplitudes limit the interpretation; this is not a signal recovered from an independent curvature measurement.}
 \label{fig:exteriorPrime}
\end{figure}

The inverse map is not uniformly stable. If an individual complex curvature mode carries an error $\eta_j^I$, its normalized error is $e^{3\tau/2}\eta_j^I/(\varepsilon B_j^I)$, and
\begin{equation}
 |\Delta\mathcal P_{I,N}|\le\frac{2e^{3\tau/2}}{|\varepsilon|}\sum_{j\le N}\frac{|\eta_j^I|}{|B_j^I|}.
 \label{eq:errorbound}
\end{equation}
The Gaussian residue damping and the common radial exponential make high-mode and large-area inversion sensitive to errors. Already for $N=24$ the relative inverse gain in Fig.~\ref{fig:inverseTest}(c) spans more than four orders of magnitude, reaching $5.5\times10^4$ for the highest mode, and it is nearly identical for the two invariants. A practical estimator could replace $1/B_j^I$ by the regularized $(B_j^I)^*/(|B_j^I|^2+\lambda^2)$ with $\lambda>0$, at the cost of attenuating the corresponding arithmetic peaks. Recovering complex modes from a real, finite radial interval is a separate inverse problem, requiring a fit to the known transfer basis and an assessment of its conditioning. The present calculation uses model-resolved modes rather than independent curvature measurements. The common prime comb is therefore a conditional mathematical consistency identity of the entropy--geometry model and the classical explicit formula, not evidence for RH or a derivation of the primes from independent gravitational dynamics.

\section{Logarithmically corrected background}
\label{sec:log}

To examine the dependence on the background, one may prescribe $S_0(E)=E+\alpha\ln E$ with $\alpha>0$ and retain the zero-residue correction $\delta S_\zeta(E)$. Combining the canonical logarithm of Ref.~\cite{JusufiAnand} with the microcanonical residues would mix two ensembles, and, as shown in Sec.~\ref{sec:geometry}, the canonical ensemble does not itself supply the oscillations. A logarithm can, however, arise within a single microcanonical ensemble from a higher-order pole at $s=1$. If $Z(s)\simeq C(s-1)^{-\nu}$, the inverse Laplace transform gives $\Omega\propto e^EE^{\nu-1}$, so $S_{\rm micro}=E+(\nu-1)\ln E$, whereas the canonical Legendre transform gives $E+\nu\ln E$. The minimal arithmetic example is a gas with one bosonic and one fermionic primon per prime~\cite{Spector},
\begin{equation}
 Z_{\rm BF}(s)=\frac{\z(s)^2}{\z(2s)}=\sum_{n\ge1}\frac{2^{\omega(n)}}{n^s},
 \label{eq:ZBF}
\end{equation}
where $\omega(n)$ is the number of distinct prime factors of $n$. Its double pole gives
\begin{equation}
 \Omega_{\rm BF}(E)\simeq\frac{6}{\pi^2}e^E\left[E+2\gamma_{\rm E}-1-\frac{2\z'(2)}{\z(2)}\right],
 \label{eq:OmegaBF}
\end{equation}
with $\gamma_{\rm E}$ the Euler--Mascheroni constant, which agrees with the exact count $\sum_{n\le x}2^{\omega(n)}$ to about $10^{-6}$ at $x=10^6$. Hence $S_{\rm micro}=E+\ln E+\text{const}+\delta S_\zeta$, with $\alpha=1$. The factor $1/\z(2s)$ again produces poles at $s=\rho_j/2$, now with residues $\z(\rho_j/2)^2/[\rho_j\z'(\rho_j)]$ and relative envelope $e^{-3E/4}/E$. This gas therefore yields a logarithmically corrected background with $\ell_\zeta^2=G/\pi$ together with zero oscillations of the same frequencies, within one ensemble. The mode weights differ from Eq.~(\ref{eq:weight}), but the frequencies, the gap structure, and the inversion target, Eq.~(\ref{eq:primeComb}), are unchanged. In the numerical illustration below we retain the squarefree residues and treat $\alpha$ as a free parameter. To first order in $\delta S_\zeta$, Eq.~(\ref{eq:EGmap}) gives
\begin{equation}
 f_{0,\alpha}(r)=1-\frac{2GMr}{r^2+\ell_\zeta^2},\qquad \ell_\zeta^2=\frac{\alpha G}{\pi},
 \label{eq:falpha}
\end{equation}
while the zero-residue correction is transferred with a modified radial factor,
\begin{equation}
 \delta f_\alpha(r)=P_\alpha(r)\,\frac{\dd\delta S_\zeta}{\dd E},\qquad P_\alpha(r)=\frac{2GMr^3}{(r^2+\ell_\zeta^2)^2}.
 \label{eq:Palpha}
\end{equation}
The normalized lapse perturbation $\delta f_\alpha/P_\alpha$ retains the mode phases $\gamma_jA/(8G)$ and the envelope $e^{-3A/(16G)}$. The curvature operators differentiate the radial prefactor and, for the Kretschmann response, also depend on the background lapse. They therefore change the mode weights while preserving the phases and the gap structure of the intensity kernel. Since $R[f_{0,\alpha}]\neq0$ in general, the Ricci imprint is the residual $R-R[f_{0,\alpha}]$, which is still given exactly by Eq.~(\ref{eq:Rlinear}).

We repeated the analysis of Fig.~\ref{fig:gaps} for $\alpha=\pi$ ($\ell_\zeta=1$) and $M=1.2$ ($r_+\simeq1.86$, $\tau_+\simeq5.45$), with the same $N$, $\sigma$, and windows. All $22$ intensity peaks again lie within $0.05$ of a dominant gap, and the leading relation $\delta\mathcal K\simeq-2f_{0,\alpha}''\,\delta R$ holds to $3.1\%$ for $7\le\tau\le18.5$. The Kretschmann linearization is again the more restrictive one: at $\varepsilon=1$, $|\delta f''/f_{0,\alpha}''|$ reaches $1.5\times10^2$ near the horizon.

\section{Discussion and limitations}
\label{sec:discussion}

Equations~(\ref{eq:Rtransfer})--(\ref{eq:Tj}), (\ref{eq:Ktransfer})--(\ref{eq:Qj}), and (\ref{eq:bothkernel}) give the Ricci and Kretschmann responses and their exact finite-mode intensity kernels, while Eq.~(\ref{eq:main}) is the corresponding intra-model transfer law for the lapse. The oscillatory entropy residues select complex weights, the thermodynamic map differentiates them, and the area-domain intensity resolves their pair differences. Figures~\ref{fig:gaps} and \ref{fig:lag} demonstrate finite-resolution sensitivity to the dominant weighted gaps and ordinates without constituting a gravitational observation. The area variable $\tau$ is not a physical time, so no spectral ramp or plateau in black-hole time evolution follows from this construction. A diagonal operator with eigenvalues $\gamma_j$ is not a derived quantum-gravity Hamiltonian in the sense of the Hilbert--P\'olya program~\cite{BerryKeating,Connes,Giri}, and a Page curve would require an independent unitary evaporation model.

Several further limitations should be kept in view. The smoothed zero-residue component is not the full microcanonical entropy, and omitting the contour remainder cannot be justified by RH alone. As $r\to0$ the energy $E$ also tends to zero, outside the regime of the residue expansion and of the linearization; the construction therefore leaves the central geometry undetermined, and all numerical analyses use exterior windows. The reconstruction should satisfy $S'(r)>0$, horizon first-law integrability, $|\delta S'|\ll|S_0'|$, and, for the Kretschmann response, $\varepsilon|\delta f''|\ll|f_0''|$. Because of the envelope $e^{-3A/(16G)}$, the numerical illustrations necessarily use areas of order $10^2\lp^2$; that the effective geometry and the entropy--geometry map remain meaningful there is an assumption of the construction, not a result. The information-quantized levels of Eq.~(\ref{eq:levelresult}) require the independent equal-entropy-step postulate. Finally, the smoothing width $\sigma$ is part of the coarse-graining prescription. The gap-resolution statements of Sec.~\ref{sec:spectra} persist over $0.06\le\sigma\le0.15$, but this does not establish universal geometric statistics.

\section{Conclusions}
\label{sec:conclusion}

We have shown how the residues associated with the Riemann zeros in the microcanonical entropy of a squarefree arithmetic gas imprint oscillations on the curvature of an arithmetic model of black-hole geometry. On the Ricci-flat Schwarzschild background the linearized metric gives $\delta R=-(4\pi M/r)(3\,\delta S_{EE}+2E\,\delta S_{EEE})$, and at large area the first-order Kretschmann response obeys $\delta\mathcal K\simeq(8GM/r^3)\,\delta R$. Both are dominated by the third entropy derivative, and the Kretschmann approximation is valid over a much narrower range of perturbation amplitudes than the metric linearization.

Windowed intensity spectra of either response resolve the dominant residue-weighted differences of zero ordinates, and long-lag correlation spectra recover the ordinates themselves with their predicted weights. These are exact finite-mode statements that require no statistical conjecture. Since any input spectrum produces peaks at its own gaps, as confirmed by Poisson-spacing surrogates with the same residue weights, the spectra identify the input spectrum but do not test its random-matrix statistics. The gap identification persists for $0.06\le\sigma\le0.15$, within a tolerance set by the Fourier width of the window, and for a logarithmically corrected background with $\ell_\zeta=\lp$. The residue expansion underlying these statements reproduces the exact squarefree count to better than $10^{-4}$ of its oscillation amplitude.

Despite their different raw amplitudes and phases, the Ricci and Kretschmann responses yield identical normalized signals for any common finite set of nonvanishing transfer coefficients. Combined with the smooth terms of the explicit formula, this common signal converges distributionally to the weighted prime-power comb supported at $A=8Gk\ln p$, conditional on RH. Using only the zero ordinates and the smooth terms of the explicit formula as input, with no prime positions inserted, the unsmoothed inverse spectrum develops peaks at the prime powers as the number of zeros grows. There is no upper limit on the labels that can be resolved: resolving a label $x=e^{A/(8G)}$ requires ordinates up to $\gamma_N\gtrsim x$, so that 200 zeros already resolve every prime power in the range $x<32$ shown in Fig.~\ref{fig:primeReconstruction}, and about 2000 zeros resolve the individual primes near the exterior of the benchmark black hole. The integrated weights approach $\ln p/p^{k/2}$, with a mean error falling from $0.08$ at $N=50$ to $0.002$ at $N=2000$, so that primes and higher prime powers are distinguished by their weights, and the cumulative signal reproduces the Chebyshev staircase. In this precise spectral sense, the two invariants encode the same music of primes. The raw invariants need not obey this peak law, and the inverse problem is severely ill-conditioned: in the 24-zero exterior test the relative inverse gain already reaches $5.5\times10^4$. The high-cutoff arithmetic figures evaluate the common normalized sum directly, whereas the curvature inversion test uses 24 zero pairs and does not establish stable inversion at higher cutoffs.\\

Under the equal-entropy-step postulate, the area spacing is related to the interval average of the same normalized response that enters the metric perturbation, and the reconstructed family satisfies a horizon first-law identity at fixed couplings. The microcanonical ensemble is essential to the construction: the canonical energy fluctuations $\Delta E\sim E$ erase the zero oscillations, whereas a logarithmic correction can be retained microcanonically through the boson--fermion gas $\z(s)^2/\z(2s)$. A covariant dynamical derivation and a universal limit for the curvature correlations remain open problems.\\

\begin{acknowledgments}
The author acknowledges the assistance of AI tools in developing numerical code, checking equations, and editing the manuscript. The author takes full responsibility for the scientific results and the content of the manuscript.
\end{acknowledgments}

\end{document}